\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz,url}
\definecolor{teal}{rgb}{0.04,0.41,0.42}
\providecommand{\href}[2]{#2 (\url{#1})}
\newtheorem{result}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}

\newcommand{\BL}{\mathcal B}

\title{A Three-Port Obstruction for the Erd\H{o}s--Gy\'arf\'as Problem}
\author{Nicol\'as Iglesias Garc\'ia}
\date{Version 0.6, 22 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We study a specified 29-vertex residual with three ports and prescribed simple-path masks. The exclusion combines local path arguments with finite verification of the biconnected and end-block cases. We derive exactly this residual in the order-69 apex subtype where removing the two terminals of a 34-vertex shore leaves a bridge cutting off a triangle. This excludes that subtype, not all order-69 counterexamples. A separate companion records the partial pole census, scoped computations, and the oriented-triangle-centre bound. This draft keeps the version 0.5 evidence status where the original replay inputs are not yet available.
\end{abstract}

\paragraph{Provenance.} This editable draft was reconstructed from the public version 0.5 PDF (Zenodo record 25520900), not from its original TeX source. The public manifest records the exact release artifacts and replay limits. The author statement in that edition names Nicol\'as Iglesias Garc\'ia as sole author; generative AI tools assisted discovery, drafting, implementations, and separate checks. The editorial reconstruction separates results from the evidence necessary to reproduce them.

\section{The contract and conventions}
The Erd\H{o}s--Gy\'arf\'as conjecture asks whether every finite graph of minimum degree at least three contains a simple cycle of length a power of two \cite{erdos1993,erdos1997,bloom}. Markstr\"om \cite{markstrom} studied finite searches relating to short forbidden cycles; Heckman and Krakovski \cite{heckman} treated the cubic planar setting. Neither result is used as a proof of the order-69 interface below.

All graphs in this article are finite and simple. Path lengths count edges; every interval is integral. A graph under the \emph{three-port contract} has order 29 and distinct degree-two vertices $x,y,r$. Every other vertex has degree at least three. The graph has no $C_4,C_8,C_{16}$. The simple marked paths must have lengths in the following sets:
\[
 \BL_{xy}=\{1\}\cup[5,9]\cup[13,25],\qquad
 \BL_{xr}=\BL_{yr}=[5,8]\cup[13,24].
\]
These are allowed lengths, not an assertion that every one occurs. A triangle on $x,y,r$ is impossible because $xr$ and $yr$ are paths of length one. Other triangles are not prohibited by this observation. An $x$--$y$ \emph{anchor} is the specified simple path of length $M$. When $xy$ is absent, a geodesic anchor is shortest in the graph; when $xy$ is present, an alternate geodesic anchor is shortest after deleting only $xy$. The edge $xy$ is still present for testing the contract.

\begin{center}
\begin{tikzpicture}[x=.83cm,y=.82cm,every node/.style={font=\small}]
\draw[semithick] (0,0)--(9,0);
\foreach \x in {0,...,9} {\fill (\x,0) circle (1pt);}
\node[below] at (0,0) {$x$}; \node[below] at (9,0) {$y$};
\node[below] at (4,0) {$a_i$}; \node[below] at (5,0) {$a_{i+1}$};
\draw[teal,semithick] (4,0)--(4.4,.77)--(5.1,1.25)--(6.1,1.65);
\foreach \p in {(4,0),(4.4,.77),(5.1,1.25),(6.1,1.65)} {\fill[teal] \p circle (1.3pt);}
\node[above right,teal] at (6.1,1.65) {$r$};
\end{tikzpicture}
\par\small Figure 1. An anchor and a stem from the exterior port. The stem meets the anchor only at its endpoint.
\end{center}

\noindent\begin{tabular}{@{}ll@{}}
$J$ & the proposed 29-vertex residual; $x,y,r$ are its ports \\
$M,d$ & anchor length and shortest exterior stem length, respectively \\
$\BL_{uv}$ & permitted simple-path lengths for the two ports $u,v$ \\
$B_w$ & the physical triangular-bridge subtype defined in Proposition~\ref{p:bw}
\end{tabular}

\paragraph{Verification conventions.} An \emph{analytic proof} is a mathematical deduction spelled out in the text. A \emph{literal exhaustive check} covers the stated finite domain and uses actual simple paths, cycles or degree tests; it is publicly replayable only when its exact inputs, program and invocation are available. An independent implementation may corroborate a result without regenerating an upstream domain. A \emph{control} tests one or more instances and is not an exhaustion. A \emph{marked profile} or \emph{arithmetic key} describes data with distinguished roles or integer parameters, not an unmarked graph. A Burnside count, if used for a declared action, counts orbits of that domain, not graph isomorphism classes in an unspecified larger domain. A stopped job contributes no negative result. The companion applies these distinctions to the census and finite catalogues.

\section{The physical order-69 triangular bridge}
Ducoffe and Dumitru \cite[Theorem~2.3]{ducoffe} show that a minimal counterexample with a cut vertex $z$ has two equal components after deleting $z$, and exactly two cubic neighbours of $z$ in each. At order 69 each component has order 34. We use the external finite result $D(33)$ of Devine \cite{devine}: a nonempty graph on at most 33 vertices with no power-of-two cycle has degree shortfall $\sum_v\max(0,3-\deg v)\ge3$.

\begin{proposition}[Transfer in the $B_w$ subtype]\label{p:bw}
Suppose an avoiding graph of order 69 and minimum degree at least three has an apex $z$ with an order-34 component $H$ of $G-z$. The only neighbours of $z$ in $H$ are $a,b$, both of degree two in $H$. If $K=H-\{a,b\}$ has a bridge cutting off a triangle, then the other side of that bridge is an induced 29-vertex graph satisfying the three-port contract.
\end{proposition}
\begin{proof}
If $ab$ is present, deleting $a,b$ leaves order 32 with at most two units of shortfall, contrary to $D(33)$. If $H$ has a cut vertex $v$, choose a component $U$ of $H-v$ containing at most one of $a,b$. Keep $v$ when it has at least two neighbours in $U$, and otherwise omit it; in either case the nonempty induced piece has order at most 33 and shortfall at most two. Thus $H$ is biconnected.

A common neighbour of $a,b$ in $H$ would give $C_4$ through $z$. Thus $K$ has four distinct marks adjacent in $H$ to $a$ or $b$; only these can have a shortfall, at most one each. The graph $K$ is connected, or one component would have shortfall at most two. Each side after the bridge is removed has shortfall at least three by $D(33)$; their sum is at most six, since cutting one edge adds at most two. In particular every mark has degree two in $K$, and each side has exactly two marks. It has one neighbour of $a$ and one of $b$: otherwise deleting an endpoint of the bridge disconnects $H$. Each side contains at least two vertices, since $K$ has minimum degree two. Neither bridge endpoint is a mark: a marked endpoint would have degree one in its side, and deleting that leaf leaves at most two units of shortfall in a nonempty piece. The shortfall calculation also forces the two bridge endpoints to have degree two in their respective sides.

Label the three ports of the 29-side $x,y,r$ and those of the triangle $x',y',r'$ so the crossing edges of the large side are exactly $xa,yb,rr'$, while $ax'$ and $by'$ are the remaining edges at $a,b$ in $H$. The three large ports are cubic in $G$ and degree two in their side; its other vertices have degree at least three. The following paths are simple and exterior except for their endpoints:
\begin{center}\small\begin{tabular}{c|l|l}
Pair & Vertex lists & Lengths\\\hline
$xy$ & $xazby,\;xax'y'by,\;xax'r'y'by$ & $4,5,6$\\
$xr$ & $xax'r'r,\;xax'y'r'r,\;xazby'r'r,\;xazby'x'r'r$ & $4,5,6,7$\\
$yr$ & reflect $x\leftrightarrow y$, $a\leftrightarrow b$, $x'\leftrightarrow y'$ & $4,5,6,7$
\end{tabular}\end{center}
Joining any applicable witness of length $4,5,6,7$ to a simple interior path excludes, respectively, interior lengths $\{4,12,28\}$, $\{3,11,27\}$, $\{2,10,26\}$ and $\{1,9,25\}$. This produces exactly the allowed masks above as necessary conditions. The cycle exclusions are inherited. An independent check recovered the eleven witnesses from the seam edges and verified the degree and transfer arguments; it did not re-audit $D(33)$.
\end{proof}

\section{The length-16 exclusion}
\begin{result}[On-anchor case]
Under the three-port contract, no simple $x$--$y$ path of length 16 contains $r$.
\end{result}
The two allowed subpaths to $r$ must each have length 8. Number the 17 anchor vertices $0,\ldots,16$, with $r=8$. With at most three chords, the 14 ordinary anchor vertices require at least eight distinct ordinary vertices to meet the exterior. The detached-component exclusions and the connected-exterior check below are the finite parts of the argument. The release includes an independently implemented, self-contained reconstruction of those finite inputs, independently checked on the exact on-anchor domain.

\begin{lemma}[Two-vertex detached component]\label{l:two}
If an exterior component comprises two vertices, its pairs of anchor contacts are, up to exchange of the vertices and reversal of the anchor, $(\{0,3\},\{3,6\})$ or $(\{1,4\},\{4,7\})$. In either case there is no further spoke from this component and no anchor chord.
\end{lemma}
\begin{proof}
Let the exterior edge be $uv$. Each endpoint has at least two anchor neighbours. Start with the bare anchor; for each pair of anchor positions insert two spokes from one exterior vertex. Keep a pair only if no port exceeds degree two and every present simple marked path and simple cycle meets its mask. This gives 40 pairs. Test unordered pairs with repetition from this list on $u,v$ with the edge $uv$ present, leaving four ordered-by-label-set patterns: the two in the lemma and their reflections $(\{9,12\},\{12,15\})$, $(\{10,13\},\{13,16\})$. For each, test every missing anchor chord and every missing spoke separately; none is legal. Appendix~\ref{a:checks} gives the finite test and the release includes a small independent implementation. Deleting edges preserves the tested upper-degree and path/cycle conditions, so selecting two spokes each cannot miss a larger configuration. Conversely, once no single extra edge is admissible, no larger extension is admissible.
\end{proof}

If the remaining exterior component has order ten, reverse the entire anchor if necessary to put the two-vertex component into one of the two representatives in Lemma~\ref{l:two}. Reversal swaps $x,y$, fixes $r$, and preserves the masks. In these labels positions 2 and 9 must contact the larger component since they have neither a chord nor a spoke to the two-vertex component. Before reversal, the reflected representatives use positions 14 and 7. Paths between their contacts have lengths $0,\ldots,9$; an ear using such a path has length $2,\ldots,11$. The literal obstructions in order are
\begin{center}
\begin{tabular}{ll}
First pattern & $C_8,\ xy(12),\ xr(9),\ 6\times C_{16},\ ry(27)$\\
Second pattern & $C_8,\ xy(12),\ xr(10),\ xr(11),\ xr(9),\ 4\times C_{16},\ xy(27)$
\end{tabular}
\end{center}
Here $uv(k)$ denotes a forbidden simple marked path of length $k$. The remaining detached possibilities are excluded as follows. An exterior singleton needs three spokes, and no triple passes the literal test. No two order-two components coexist: the ten unordered pairs of the four patterns fail. For order $3$ through $6$, generate all connected $C_4$-free internal graphs by adding a vertex to every nonempty neighbour subset and taking canonical representatives. This is exhaustive because a leaf of a spanning tree can be removed without disconnecting the graph. For each internal graph $H$ and each vertex $u$, choose exactly $\max(0,3-d_H(u))$ distinct spokes to the anchor. Dropping any surplus spokes preserves the necessary tests. Enumerate these choices with the marked-degree and simple path/cycle tests, rejecting any violating partial graph. The four internal domains have sizes 2, 3, 8 and 19 and no complete spoke assignment survives. Thus $2+10$ was the only possible disconnected partition.

For a connected exterior, pass to a spanning tree and retain one exterior contact for each ordinary anchor position involved. On each 12-vertex tree, form a graph on pairs (ordinary anchor position, tree vertex); distinct positions are compatible if their tree distance plus two makes a legal individual ear. Any set of eight contacts would induce a clique of size eight. Version 0.5 reports 551 free trees and the following maximum-clique histogram ($3,4,5,6,7$): $(1,135,327,86,2)$. It also reports 26, 82, 134 and zero legal anchor chord sets of sizes one through four. The inherited public tree driver imports helpers not listed in the published manifest. The new self-contained driver reconstructs the same tree domain by leaf insertion and uses canonical rooted parenthesis codes, then a separate exact, colouring-bounded clique search. It reproduced all the stated counts. The independent check of this construction confirms all 40 named obstructions in the two orientations and the three exact replay receipts. The scope and files are in the release manifest.

\begin{result}[All length-16 anchors]
Under the contract, there is no simple $x$--$y$ path of length 16.
\end{result}
Besides the on-anchor case there are the cases with $r$ exterior, with or without direct attachment to an anchor vertex. The direct attachment can be at position 4 or 12 (exchanged by reflection), but not both. The direct verification considers both connected and disconnected exteriors; in the latter, it generates small detached components, compatible chords and rooted trees in the component containing $r$. Each required anchor contact is assigned subject to its individual distance and pairwise ear masks. The reported 58 terminal assignments are ruled out by literal tests. The no-direct connected case has no completed assignment; the disconnected case splits by the order of the component containing $r$ (orders 3 and 4 by projected skeletons, 5--7 by internally legal graphs, and larger orders by detached sizes 1--4). The two exterior checker sources are in the earlier public supplement \cite{supp}. The direct, no-direct small tiers and no-direct larger tiers were all rerun from those sources for this draft; see the manifest for commands and receipts.

\section{Biconnected graphs}
\begin{proposition}[Lengths 13, 14 and 15]\label{p:long}
Under the contract, a shortest $x$--$y$ path, when one exists, has none of these lengths.
\end{proposition}
A shortest anchor has no chord. An exterior vertex has at most two contacts; two must be consecutive to avoid a shortcut or a 4-cycle. Distinct double contacts have different starts. Replacing $16-M$ anchor edges by their corresponding two-edge detours would give a simple path of length 16, already excluded. Thus for $M=13$ at most two doubles are allowed, and for $M=14$ at most one. The check enumerates the starts, remaining singleton or empty contacts and all exterior degree completions. A row below denotes a separate check for each indicated $p$; all 15 cells gave zero survivors in a fresh replay.
\begin{center}\begin{tabular}{c|l|c|c}
$M$ & Position of $r$ & Double-contact count $p$ & Cells\\\hline
13 & exterior, 5, 6 (separately) & $0,1,2$ & $3+3+3$\\
14 & exterior, 6, 7 (separately) & $0,1$ & $2+2+2$
\end{tabular}\end{center}
For $M=15$, no exterior vertex can have two contacts. The 13 ordinary positions other than the endpoints and a possible on-anchor $r$, and the two degree-two endpoint ports, require at least 15 exterior contacts; only 13 exterior vertices exist.

\begin{proposition}[Whole length-8 exclusion, using the length-16 result]
A biconnected graph satisfying the contract has no simple $x$--$y$ path of length eight.
\end{proposition}
If $r$ lies on the anchor, the two segments have total length eight, but each must be at least five. Otherwise take a shortest exterior stem of length $d$ ending at anchor position $c$. Its two continuations along the anchor give admissible paths. The longer anchor segment has length at least four and the marked paths have length at most 24, so $1\le d\le20$.

\begin{center}\begin{tabular}{c|p{94mm}}
Stem length & Coverage reported in version 0.5\\\hline
$1,2,3$ & First- and second-ear bases and compatible degree completions. Fresh replay: 547, 4,151 and 3,066 completion calls; none accepted.\\
$4$ & Both port-to-stem lengths must equal eight, so $c=4$ and all three arms have length four. The public checker regenerates 80 canonical dead-host remnants.\\
$5,\dots,20$ & Removing the stem endpoint and using biconnectivity gives a shortest cross-ear. The check covers reflected positions, arm endpoints and cross-ear lengths $1$ to $21-d$: 5,826 bases, 7,310 covers, 3,508 arm projections, 6,398 completion calls, zero leaves.
\end{tabular}\end{center}
Any shorter-stem anchor used for a prune must already be excluded. All three public source tiers are listed in \cite{supp}. The $d=4$ no-argument checker was replayed and gives 20 remnants at raw exterior demand 15 and 60 at demand 16, zero failures. For $d=5$ through $20$, we also reproduced all 16 distance runs: 5,826 bases, 7,310 covers, 3,508 arm projections and 6,398 completion calls, none accepted. The original 80-row residual array was recovered and matched the full multiset and dead-host groupings; this is distinct from standalone regeneration. The companion proves the small-tier ear split and records an independent check of the exact order-budget bounds. The coverage arguments and exact invocations are documented in \texttt{notes/l8-search-recipe.md}.

\paragraph{Length nine.} A chordless length-nine anchor has at most one contact per exterior vertex and two contact vertices cannot share an exterior neighbour. For the latter, a four-edge detour gives $C_4$ at gap zero, a forbidden marked length $12,11,10$ at gaps one through three, $C_8$ at gap four and a shortcut at larger gaps. Thus exterior contact vertices induce a matching. If $xy$ is absent, $r$ is outside the anchor and all ten positions need contact. With $s$ contact and $t$ noncontact vertices, $s+t=19$ and $2s-1\le s+t$. Hence $s=10$ and all contact vertices match, with one at each label. A matching edge has gap three: gaps one and two give $C_4$ and length ten, and larger gaps shortcut. The odd chains $\{1,4,7\}$ and $\{2,5,8\}$ preclude such a perfect matching.

\begin{proposition}[Length nine when $xy$ is present]\label{p:m9xy}
Under the stated $J_{29}$ contract, if $xy$ is present, the shortest $x$--$y$ path in $J-xy$, when one exists, cannot have length nine.
\end{proposition}
\begin{proof}
Assume such a path has vertices $a_0=x,a_1,\ldots,a_9=y$. With $xy$ it is a 10-cycle. The port $r$ is exterior: two admissible legs cannot sum to nine. The endpoints already have degree two, so the only contact labels are $1,\ldots,8$, all of which occur. Let $S$ be the exterior contact vertices, $T$ the other exterior vertices, and let $s=|S|$, $t=|T|$. The matching property proved above holds in the alternate case as the ears avoid $xy$. If a matching edge joins distinct labels its gap must be three by the same argument. Hence matching edges are restricted to equal labels or neighbouring labels in the chains $\{1,4,7\}$, $\{2,5,8\}$, $\{3,6\}$.

A simple stem of length $d$ from $r$ to $a_i$ wholly exterior except for $a_i$ can be completed along the 10-cycle to the four simple marked lengths
\[
 d+i,\quad d+i+1,\qquad d+9-i,\quad d+10-i.
\]
For $d\le4$ the smaller number in each consecutive pair is at most 12. To satisfy the marked mask, each pair must therefore lie in $[5,8]$, so its smaller number lies in $[5,7]$. Their sum is $2d+9\le14$, giving $d\le2$. The inequalities $5\le d+i,d+9-i\le7$ then force $i\in\{4,5\}$ for each of $d=1,2$. In particular no length-three or length-four stem exists.

Let $m$ be the number of matching edges, $U$ the number of vertices in $T$ with no contact neighbour, and $\epsilon=\mathbf{1}_{r\in S}$. Exterior incidences at $S$ satisfy
\[
 2s-\epsilon\le2m+t-U,\qquad 2m\le s,\qquad s+t=19.
\]
Thus $8\le s\le10$, and if $r\in T$ then $s\ne10$.

\emph{If $r\in T$.} At $s=9$ the degree budget forces $U=0$. At $s=8$ there is one vertex per label, hence at most three matching edges and $U\le1$. The port must have a contact neighbour $c$: otherwise $r$ and both its neighbours would be unattached since any such attachment through a neighbour makes a length-three stem. The label of $c$ is 4 or 5, and $c$ is unmatched because a matching mate would make a length-three stem. The other neighbour of $r$ is in $T$ and unattached, again by the length-three obstruction. Hence $U\ge1$, excluding $s=9$. For $s=8$, refusing matches at the sole vertex of label 4 or 5 removes all edges from its three-label chain; the other two chains each contribute at most one pair. Thus $2s=16>4+11-1$, a contradiction.

\emph{If $r\in S$ is unmatched.} Its label is again 4 or 5. Its sole exterior neighbour $e$ belongs to $T$, and has at least two further neighbours in $T$, since $e$ is ordinary and can only meet one contact. Neither further neighbour can be attached: attachment to a contact other than $r$ yields a length-four stem, and attachment to $r$ violates the latter's degree. Thus $U\ge2$. For $s=9$ the degree bound gives $U\le1$ and for $s=10$ it gives $U=0$. For $s=8$ the unmatched middle label again implies $m\le2$, giving $U\le4+11-15=0$.

\emph{If $r\in S$ is matched.} The length-one and length-two stems at $r$ and its mate have labels 4 or 5. The distinct-label gap rule forces the labels to agree. If $s=9$, this exhausts the only duplicate, so both ends of that three-label chain are stranded; at most three pairs remain possible in total, contrary to $17\le2m+10$. If $s=10$, the degree bound forces a perfect matching. The two three-label chains have odd initial populations, so the two duplicates must add one vertex to each. The equal middle labels in $r$'s chain are already paired, stranding its ends again. This contradicts a perfect matching.
\end{proof}
The earlier 6,105-prefix replay corroborates this same branch computationally; it is not needed by the proof. The public C++17 checker was rerun for this draft. This proposition does not modify the proof status of any other path length or the upstream order-69 reduction.

\paragraph{Longer alternate anchors.} The alternate $M=15$ forms a $C_{16}$ with $xy$. The independent finite check for alternate $M=13,14,17$ gave no survivors in the fresh replay of its 18 cells. For the large-distance bound let $A$ count anchor positions demanding exterior contact and $F=28-M$ count exterior vertices. Let $p,q_1,z_0$ count double, single and unattached exterior vertices. Then $A\le 2p+q_1$ and $p\ge A-F$. Two double contacts cannot be adjacent (a gap-one ear creates $C_4$ or an outer ear shortcuts). A single contact can adjoin at most one double, and an unattached vertex at most two: the admissible double starts in the latter case must differ by exactly two, else a shared anchor vertex gives $C_4$, an outer ear at gap four gives $C_8$ or a longer gap shortcuts. For a single label $i$, the only candidate double starts give pairs $\{i-3,i-2\}$ or $\{i+2,i+3\}$; allowing both shortcuts. Consequently $p-1\le q_1+2z_0\le2F-A$, allowing for the one exterior port. It follows that $2A\le3F+1$, excluding $M\ge18$ even when $A\ge M-2$, and $M=17$ without $xy$ where $A=18,F=11$.

\paragraph{Short geodesics.} The remaining lengths are 5, 6, 7 when $xy$ is absent, and 5, 6 when it is present (7 with $xy$ would form $C_8$). In each case $r$ is exterior because an on-anchor $r$ would require two segments of length at least five. Index the rows by $(M,\mathbf{1}_{xy\in E(J)},d)$ where $d$ is the shortest stem length. The ranges are $d=1,\ldots,21$ for $M=5,6$ in both regimes and $d=1,\ldots,20$ for $M=7$ without $xy$. Each base is filtered by the shortest stem and cross-ear distances, port degrees, and literal path and cycle masks. Reflection interchanges $x,y$; their masks relative to $r$ agree.
\begin{center}\small\begin{tabular}{lrrrrrrr}
$xy$ & $M$ & Runs & Cells & Ears & Bases & Packed & One-edge\\\hline
no & 5 & 21 & 312 & 18,520 & 3,141 & 4,230 & 13,946\\
no & 6 & 21 & 418 & 27,216 & 5,008 & 960 & 20,364\\
no & 7 & 20 & 360 & 26,572 & 4,342 & 144 & 14,062\\
yes & 5 & 21 & 312 & 18,520 & 1,068 & 4,112 & 5,407\\
yes & 6 & 21 & 418 & 27,216 & 2,010 & 663 & 6,975\\\hline
Total &&104&1,820&118,044&15,569&10,109&60,754
\end{tabular}\end{center}
The third implementation agrees on all 104 keyed rows, with 64,325 completion calls. All three give zero survivors; completion counters measure different algorithms. The third was replayed with undefined-behaviour checks in the version 0.5 account. The three retained source lanes were rerun separately for this version and their 104 keyed receipts matched. The comparison binds the original four input lines for each row to their SHA-256 digests, checks the common geometry and survivor columns, and preserves the separate completion counts. Those original inputs are not distributed in this edition, so the short-geodesic result is not independently replayable from this release alone. The archived results are conditional on both the length-eight and length-sixteen exclusions.

\section{The end-block reduction}
\begin{result}[Three-port obstruction, computer-assisted]\label{t:obstruction}
No graph of order 29 satisfies the contract, with or without connectivity.
\end{result}
The finite end-block calculation in version 0.5 uses this local bound: a connected graph of order $s\ge3$ with $p\le3$ inherited ports of degree two, at most one further degree-two vertex, all other degrees at least three, and the inherited cycle and path conditions has $s\ge17-p$. The search considers $s=3,\ldots,16-p$ and all permitted port placements (for two ports it may relax to the wider $xy$ mask). It labels vertices by breadth-first discovery from a maximum-degree vertex, considers later discovered neighbours and the next consecutive batch of fresh labels, and prunes only conditions impossible under any completion. It does not rely on an external graph catalogue. The reported check covered 50 parameter pairs and 66,260,088 nodes with zero eligible marked graphs before imposing biconnectivity. Its exact source was absent from the inherited public archive and was recovered separately. The repaired historical source, not redistributed in this edition, returns failure on either \texttt{marked} or \texttt{survivors} and reproduces the historical receipt byte for byte. Here \texttt{marked} counts encodings that admit at least one eligible marking, not the total number of eligible markings. A separate new implementation also found zero in both columns for all 50 pairs in ordinary and undefined-behaviour-checked builds; it has distinct traversal counts. An independent implementation reproduced its per-order counts and checked both the geometric controls and the receipt gate. See \texttt{notes/endblock-coverage.md}.

\begin{proof}[Reduction using the local bound]
A leaf block of a connected graph with a cut vertex cannot be a bridge, since its noncut endpoint would have degree one. Its cut vertex is ordinary (it has at least two internal incidences and one outside), and only that cut vertex can contribute a further internal degree-two vertex. Two leaf blocks share at most one vertex and no ports. With respective port counts $p_1,p_2$, where $p_1+p_2\le3$, they require at least $(17-p_1)+(17-p_2)-1\ge30$ vertices. If the graph is disconnected, take a leaf block or a whole cut-free component in each of two components; minimum degree two ensures each component has at least three vertices. The two chosen blocks are disjoint and now require at least 31 vertices. The biconnected case is excluded by the preceding section.
\end{proof}

\paragraph{Physical consequence.} Proposition~\ref{p:bw} and Theorem~\ref{t:obstruction} exclude the stated $B_w$ triangular bridge subtype in the order-69 apex branch, using the external finite result $D(33)$. This does not establish that an arbitrary order-69 graph has that separator, or that the other apex interfaces must be triangular. It makes no claim about order 68 or the whole conjecture.

\section{A separate matching-cut identity}
\begin{proposition}
Let $A,B$ be disjoint sides joined by exactly three edges, the matching $a_i b_i$ for $i=1,2,3$. Let $P_A(i,j)$ and $P_B(i,j)$ be the respective sets of simple terminal-to-terminal path lengths on their own sides. Then the lengths of simple cycles meeting both sides are precisely
\[
 \bigcup_{1\le i<j\le3}\bigl(2+P_A(i,j)+P_B(i,j)\bigr),
\]
with pairwise set addition.
\end{proposition}
\begin{proof}
A crossing cycle uses a positive even number of cut edges, hence two. The remaining paths lie in disjoint sides and connect the corresponding terminals. Conversely any two such paths and the two edges form a simple cycle because the sides are disjoint and the matching terminals are distinct.
\end{proof}
The identity alone does not force a physical separator to exist. When vertices are shared or identified, paths must also record any shared interior vertices; otherwise a closed walk can be mistaken for a simple cycle. With a larger matching cut, each side supplies disjoint paths and their union with crossing edges must make one alternating cycle.

\begin{center}
\begin{tikzpicture}[x=1cm,y=.78cm,every node/.style={font=\small}]
\draw[rounded corners=3pt] (0,0) rectangle (2.5,2.7) (5.3,0) rectangle (7.8,2.7);
\node at (.72,1.35) {$A$}; \node at (7.08,1.35) {$B$};
\foreach \i/\j in {1/.55,2/1.35,3/2.15} {\draw[teal,semithick] (2.5,\j)--(5.3,\j);\fill[teal] (2.5,\j) circle (1.4pt) (5.3,\j) circle (1.4pt);\node[left] at (2.46,\j) {$a_\i$};\node[right] at (5.34,\j) {$b_\i$};}
\end{tikzpicture}
\par\small Figure 2. A crossing simple cycle uses exactly two of the three matching edges.
\end{center}

\appendix
\section{Verification recipe and artifact status}\label{a:checks}
The file \texttt{MANIFEST.json} names the version, scope, exact available local files, links, and commands. It also records missing dependencies; a hash without an available artifact is not a replay route.

\paragraph{Small L16 filter.} For each tested partial graph, first reject a marked degree above two. From each marked source, run depth-first search with a visited set, stopping at the target and testing every attained length against the marked mask. For cycles, start at the least numbered vertex of a candidate cycle, recurse through unvisited vertices with larger labels to depth 15, and permit return to the start only when testing lengths 4, 8 or 16. The tested edges of any simple path or cycle persist under addition. This proves correctness of the monotone rejection used in Lemma~\ref{l:two}. The script \texttt{two\_component.py} checks 40 individual contact pairs, their 820 unordered pairs with repetition, and the possible one-edge extensions of the four survivors. It separately tests a legal partial anchor and three planted changes violating the marked degree, the path mask or a cycle ban. The remaining two on-anchor scripts cover other detached component sizes and the connected exterior. The finite domain and proof of these checks are detailed in \texttt{notes/l16-on-anchor-coverage.md}.

\paragraph{Degree completion.} For a partial graph and deficient vertex $u$ choose the admissible neighbours using the literal tests. If fewer remain than the degree deficit, no completion exists. Otherwise enumerate all sets of the needed size (or add edges one at a time and recurse). Every complete target contains at least one such choice. A quotient by twins is valid only for vertices interchanged by an automorphism of the current labelled state that fixes the marked vertices and all branch data. These checks explain the relevant generic pruning rules; they are not a proof that any omitted wrapper has a complete domain.

\paragraph{End-block status validation.} The old implementation's success code is documented as checking only \texttt{survivors=0}. A usable receipt must have exactly one complete row for each of the 50 $(s,p)$ pairs, with both \texttt{marked=0} and \texttt{survivors=0}. The release includes a fail-closed validator for a normalized TSV and regression tests with fabricated inputs. The normalized validator is separate from the recovered C++ source and its direct exit-code repair; the latter reproduces all 50 historical rows byte for byte but is not distributed here.

\end{document}